\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{xcolor,hyperref}
\definecolor{ink}{HTML}{175169}
\hypersetup{colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,
pdftitle={The cost of short windows in frequency recovery with a polynomial trend},pdfauthor={Etsuo Kato}}
\providecommand{\tightlist}{\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}}
\title{\bfseries The cost of short windows in frequency\\recovery with a polynomial trend}
\author{Etsuo Kato}
\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We estimate the frequency of a real sinusoid from \(n\) consecutive samples in the presence of an arbitrary polynomial of degree less than \(k\) and deterministic errors bounded by \(\varepsilon\). Let \(A>0\) be the amplitude floor, \([\beta,\pi-\beta]\) the frequency band, and \(s=\sin(\beta/2)\). Exact identification for every phase is possible precisely when \(n\ge k+4\). At \(n=k+4\) the minimax absolute error is comparable, up to band-dependent factors, to

\[
\min\{1,k^{-1}\log(1+k\varepsilon/(As^k))\}.
\]

The small-noise amplification factor therefore grows exponentially in \(k\). The critical sampling ratio is \(1/s\). When \(n/k\) exceeds \(1/s\) by a fixed margin, sufficiently small relative noise yields error of order \(\varepsilon/(An)\) uniformly in the degree.

Below this ratio by a fixed margin, exponentially small noise can conceal a fixed frequency gap. For identifying windows with \(k/n\to v\in[0,1]\), we compute the limiting minimax error as a function of the exponential decay rate of vanishing relative noise. For limiting degree fractions \(v\le s\) the limiting error is zero for any vanishing noise sequence. For \(v>s\) the limiting error is zero even at the critical noise exponent. The proof combines a finite Fourier transform of discrete Chebyshev polynomials with a dual description of polynomial approximation on the grid.
\end{abstract}
{\small\noindent \textbf{Keywords} --- frequency estimation, polynomial trend, deterministic minimax error, Hahn polynomials, Gegenbauer polynomials, annihilating filters\\
\textbf{MSC 2020} --- 94A12, 41A10, 65T40, 33C45, 41A60\par}

\section{Observation model and results}
Let \(m\ge0\) be an integer, \(k=m+1\), \(0<\beta<\pi/2\), and set \(I=[\beta,\pi-\beta]\), \(W=\pi-2\beta\), \(s=\sin(\beta/2)\). We observe

\[
y_j=p(j)+a\cos(j\omega+\phi)+w_j,\qquad 0\le j<n,
\]

where \(p\) is a real polynomial of degree less than \(k\), \(a\ge A>0\), \(\omega\in I\), \(\phi\in\mathbb R\), and \(\|w\|_\infty\le\varepsilon\). Neither the polynomial coefficients nor the amplitude have upper bounds. The same model describes observations of the logarithm of \(\exp(p(j))\exp(a\cos(j\omega+\phi))\) with errors added after taking logarithms.

Write \(\rho=\varepsilon/A\) and let \(R_{n,k}(\rho)\) be the infimum over maps \(\widehat\omega:\mathbb R^n\to I\) of the supremum of \(|\widehat\omega(y)-\omega|\) over this model. Scaling by \(A\) justifies the notation. Estimators may use all specified bounds. We suppress \(\beta\) and write \(\asymp_\beta\) for two-sided bounds by positive factors depending only on \(\beta\). All logarithms without a base are natural.

\textbf{Theorem 1 (identification and the shortest window).} Exact identification for all signals is possible if and only if \(n\ge k+4=m+5\). For every \(k\ge1\) and \(\rho\ge0\),

\[
R_{k+4,k}(\rho)\asymp_\beta
\min\left\{1,\frac{\log(1+k\rho/s^k)}{k}\right\}. \tag{1}
\]

For \(0<\rho\le s^k/k\), the ratio \(R_{k+4,k}(\rho)/\rho\) has order \(s^{-k}\). At \(\rho=s^k\) the error has order \(\log(1+k)/k\). Thus the linear approximation cannot hold uniformly up to this larger noise level. For fixed \(\rho>0\) the error actually equals \(W/2\) for all sufficiently large \(k\) (Section 4).

\textbf{Theorem 2 (critical sampling ratio).} Fix \(\beta\) and \(0<\eta<1\). There are positive constants \(c_1,c_2,C_1,C_2,\rho_0\) and an integer \(n_0\), depending only on \(\beta,\eta\), with the following properties for all \(n\ge n_0\) and all integers \(k\ge1\).

\begin{itemize}
\tightlist
\item
  If \(n\ge(1+\eta)k/s\) and \(0\le\rho\le\rho_0\), then \(2\rho/n\le R_{n,k}(\rho)\le C_1\rho/n\).
\item
  If \(n\le(1-\eta)k/s\) and \(\rho\ge C_2 e^{-c_2 n}\), then \(R_{n,k}(\rho)\ge c_1\).
\end{itemize}

The critical ratio is therefore \(1/\sin(\beta/2)\) in the sense of fixed margins. At \(n/k\to1/s\), Theorem 4 below proves convergence for vanishing noise. The rate remains open. The lower bound comes from approximating two distinct waves by polynomials on the sampling grid. The upper bound uses a shorter block to annihilate all trends while retaining a fixed fraction of each wave. Sliding that block leaves a number of usable lags proportional to \(n\).

\textbf{Theorem 3 (explicit finite-window bounds).} Put \(L=\lceil\pi/\beta\rceil\) and \(q=\lceil\pi/(2\beta)\rceil\). For all \(\rho\ge0\) one has \(R_{n,k}(\rho)\ge\min\{W/2,2\rho/n\}\). The following upper bounds hold.

\begin{itemize}
\tightlist
\item
  If \(n\ge2kL+6\) and \(\rho\le\sin^2\beta/8\), then \(R_{n,k}(\rho)\le4\pi\rho/(n\sin^2\beta)\).
\item
  If \(n\ge2kL+4q+2\) and \(\rho\le1/8\), then \(R_{n,k}(\rho)\le4\pi\rho/n\).
\end{itemize}
\subsection{Limiting risk across sampling ratios}
The next result complements Theorem 2 along a specified sequence. Its proof is in Appendix A. For \(0<\xi<\pi\) and \(0\le v\le1\) set

\[
\Phi(\xi,v)=
\begin{cases}
\displaystyle\int_{\xi/2}^{\arcsin v}
\sqrt{\frac{v^2}{\sin^2 t}-1}\,dt,&\sin(\xi/2)<v,\\
0,&\sin(\xi/2)\ge v .
\end{cases} \tag{2}
\]

This function is continuous, nondecreasing in \(v\) and strictly decreasing in \(\xi\) wherever positive, since increasing the lower integration limit removes a positive integral. Write \(\Phi_\beta=\Phi(\beta,v)\). For \(\tau>0\) define

\[
\omega_\ast(\tau)=
\max\bigl(\{\beta\}\cup\{\xi\in I:\Phi(\xi,v)\ge\tau\}\bigr).
\]

At zero use the right limit \(\omega_\ast(0)=\max\{\beta,\min\{2\arcsin v,\pi-\beta\}\}\). This convention excludes any interval on which \(\Phi\) vanishes identically.

\textbf{Theorem 4 (limiting minimax risk).} Let \(k=k_n\) be positive integers with \(k_n/n\to v\in[0,1]\) and \(n\ge k_n+4\) eventually. If \(\rho_n>0\), \(\rho_n\to0\) and \(-n^{-1}\log\rho_n\to\tau\in[0,\infty)\), then

\[
\lim_{n\to\infty} R_{n,k_n}(\rho_n)
=\frac{\omega_\ast(\tau)-\beta}{2}. \tag{3}
\]

For \(0\le v\le s\), the risk tends to zero for every nonnegative sequence \(\rho_n\to0\), even without a limiting decay exponent.

For \(s<v\le1\) and every \(\eta>0\) there is a \(c_\eta>0\) such that for all sufficiently large \(n\) and all \(\rho\ge0\),

\[
\begin{aligned}
\rho\le e^{-n(\Phi_\beta+\eta)}
&\quad\Longrightarrow\quad R_{n,k_n}(\rho)\le e^{-n\eta/2},\\
\rho\ge e^{-n(\Phi_\beta-\eta)}
&\quad\Longrightarrow\quad R_{n,k_n}(\rho)\ge c_\eta .
\end{aligned} \tag{4}
\]

The starting index may depend on the sequence \(k_n\) as well as on \(\beta,v,\eta\).

The limit in (3) is zero at and above \(\tau=\Phi_\beta\). At equality (3) does not specify a convergence rate. For \(0<\tau\le\Phi(\pi-\beta,v)\) the limit is \(W/2\). For \(v>s\), as \(\tau\) increases to \(\Phi_\beta\) from below, the limit is asymptotic to

\[
\frac{\Phi_\beta-\tau}{\sqrt{v^2/s^2-1}},
\]

since \(\partial_\xi\Phi(\beta,v)=-\tfrac12\sqrt{v^2/s^2-1}\). At \(v=1\), \(\Phi(\xi,1)=-\log\sin(\xi/2)\), so \(\omega_\ast(\tau)\) is \(2\arcsin(e^{-\tau})\) clipped to \(I\). In particular, when \(v=1\) and \(\tau=0\), the risk equals \(W/2\) for all sufficiently large \(n\) (Appendix A.4). The identifying-window assumption matters at this endpoint. With \(n=k+3\), Section 2 gives indistinguishable band endpoints even at zero noise.
\subsection{Related work}
Nandi and Kundu {[}NK{]} use differencing and least squares for sinusoids with a linear trend and stationary noise. Kundu {[}K{]} studies robust weighted least squares in polynomial--sinusoidal regression. Our question concerns finite-sample worst-case error as the trend degree varies. In particular, stochastic cancellation behind a frequency scale of \(n^{-3/2}\) is unavailable with arbitrary bounded errors, as the lower bound in Theorem 3 shows.

The trend is a confluent Prony term at the known node \(1\) of multiplicity at most \(k\). The two unknown simple nodes are \(e^{\pm i\omega}\). For recurrences and operator formulations see {[}PT, KP{]}. Batenkov and Yomdin {[}BY{]} analyze local accuracy for confluent Prony systems. We allow the leading trend coefficients to vanish and estimate only the angle, uniformly over the entire nuisance space.

For separated exponentials without a trend, Fannjiang, Li and Liao {[}FLL{]} give deterministic minimax bounds that include the frequency scale \(\rho/n\) under sup-norm perturbations. Our concern is the window length needed to retain that scale with a growing polynomial space. The trend space can be viewed as a cluster of \(k\) nodes fully coalesced at \(1\). Studies of near-colliding nodes {[}BDGY, BGY{]} track the effect of small intracluster separation. Here the allowed multiplicity at a known node grows, while the two unknown nodes stay uniformly separated from that node and from one another. The feasible-set argument below is the scalar case of optimal recovery {[}MR, BGY{]}.

The filter construction in Section 5 is related to extremal questions on vanishing at one under coefficient constraints {[}BEK, Er{]}. We prescribe the gain at a second point of the unit circle. Polynomial approximation of low-frequency sums also occurs in Fourier interpolation {[}CKPS{]}. Section 6 uses the discrete grid itself to locate the transition, via the Hahn difference equation {[}DLMF{]} and polynomial approximation of banded matrix functions (compare {[}BS{]}).

McBee {[}McB, §3.2, Lemma 3.1{]} uses the same Hahn operator up to normalization, \(L_N=NT_N\), and the associated spectral projection onto low-degree grid polynomials to study vanishing at one with unimodular coefficients. McBee studies both ends of the grid when the squared degree cutoff divided by \(N\) has a finite limit. Our critical regime has a degree cutoff proportional to \(N\), and Lemma 7 uses the middle row.

For odd windows the center row of the orthogonal projection onto the polynomial space is a Savitzky--Golay smoother. Schafer {[}Sch{]} discusses how its cutoff depends on degree and window length. Lemma 7 smooths the spectral cutoff of the residual operator to control its coefficient norm uniformly. Theorem 2 locates a minimax threshold by combining this construction with an indistinguishability bound that applies to every estimator. For related asymptotics of discrete Chebyshev polynomials see {[}PW{]}. Appendix A uses their Fourier transforms, related to generalized characters {[}Si{]}.

In {[}E{]}, the \(m+2\) samples per window are available across a continuum of phases for period-group recovery. Here the \(m+5\) samples form a single window with unknown phase and a sinusoidal profile. The two counts refer to different data.
\section{Exact identification}
Use \((Sx)_j=x_{j+1}\) and \(\Delta=S-1\) wherever the shifted values are available. On noiseless input \(z=\Delta^k y\) is a sinusoid of amplitude \(a(2\sin(\omega/2))^k>0\). Four consecutive values satisfy

\[
z_0+z_2=2\cos\omega\,z_1,\qquad
z_1+z_3=2\cos\omega\,z_2 .
\]

The two middle values cannot vanish simultaneously because \(0<\omega<\pi\). This determines \(\cos\omega\) and then \(\omega\).

For \(n=k+3\) choose two distinct band frequencies. At either frequency the three entries \((B,0,-B)\) are realized after differencing by a suitable phase and amplitude. Indeed a sinusoid with its zero at index one has endpoint magnitudes equal to its amplitude times \(\sin\omega\), and the differencing multiplier is nonzero. Take \(B\) sufficiently large for both original amplitudes to meet the floor. The two original waves differ on the grid by a polynomial of degree less than \(k\), since their \(k\)th differences coincide. This last assertion follows by interpolation on the first \(k\) sites and the difference recursion. A change in one polynomial makes the data identical. Truncation proves the remaining negative cases.

When \(n=k+3\) and \(z_1\ne0\), the first equation alone suffices. The fourth differenced value resolves the exceptional phase \(z_1=0\).
\section{Feasible frequencies and separation}
For each observation take the midpoint of the infimum and supremum of all compatible frequencies, or \(\pi/2\) for an empty set. This lies in \(I\) and achieves the smallest possible worst-case absolute error for each feasible observation, even if an endpoint is unattained. Two noiseless vectors can produce the same data exactly when their sup distance is at most \(2\varepsilon\), as their midpoint then works. Thus \(2R_{n,k}\) equals the supremum of the frequency gaps for such pairs. In particular, filters used to bound a gap may depend on both frequencies.

For \(F(z)=\sum_{j=0}^d f_jz^j\) put \(\|F\|_1=\sum_j|f_j|\). Applying \(F(S)\) leaves at least \(n-d\) entries with sup norm at most \(\|F\|_1\) times the input norm. Divisibility by \((z-1)^k\) removes every admissible trend.

\textbf{Lemma 5 (separation).} Let two noiseless vectors at \(\omega,\nu\) have distance at most \(2\varepsilon\). Suppose \(H\) has degree at most \(D_H\), coefficient norm at most one, a zero of order at least \(k\) at one, and zeros at \(e^{-i\omega},e^{-i\nu}\). If \(|H(e^{i\omega})|\ge g>0\) and \(M=n-D_H-1\ge1\), then

\[
\max_{1\le h\le M}|e^{ih(\omega-\nu)}-1|\le b,\qquad b=8\rho/g. \tag{5}
\]

Consequently \(|\omega-\nu|\le\pi b/2\) for all \(b\), and \(|\omega-\nu|\le\pi b/(2M)\) for \(b\le1\).

\emph{Proof.} After filtering the difference, \(|u_1e^{ij\omega}-u_2e^{ij\nu}|\le2\varepsilon\) for \(0\le j\le M\), where \(u_1=ae^{i\phi}H(e^{i\omega})/2\) and \(u_2\) is the analogous coefficient for the second signal. Subtract the value at zero rotated by \(e^{ih\nu}\) from the value at \(h\) and use \(|u_1|\ge Ag/2\). This gives (5). At lag one use \(|e^{it}-1|\ge2|t|/\pi\) for \(|t|\le\pi\). If \(b\le1\), set \(\alpha=2\arcsin(b/2)\le\pi/3\). The first gap is at most \(\alpha\) in absolute value. Inductively the next multiple has absolute value at most \(2\alpha<\pi\), so (5) brings it back to at most \(\alpha\). Hence \(M|\omega-\nu|\le\alpha\le\pi b/2\). \(\square\)

We will often use \(H=FJ\) with

\[
J(z)=\tfrac14(z-e^{-i\omega})(z-e^{-i\nu}).
\]

Here \(\|J\|_1\le1\) and \(|J(e^{i\omega})|=\sin\omega\sin((\omega+\nu)/2)\ge\sin^2\beta\). If \(\deg F\le d\), we may take \(M=n-d-3\).
\section{The shortest window at every noise level}
Write \(x=\rho/s^k\), \(\kappa_-=\tfrac12\tan(\beta/2)\) and \(\kappa_+=\tfrac12\cot(\beta/2)\). The derivative of \(\log\sin(\xi/2)\) lies in \([\kappa_-,\kappa_+]\) on \(I\).

\textbf{Upper bound.} For a compatible pair label the larger frequency \(\omega\) and put \(\delta=\omega-\nu\). Use \(F(z)=((z-1)/2)^k\) and \(M=1\). Since \(\omega\ge\beta+\delta\), Lemma 5 gives

\[
\delta e^{\kappa_- k\delta}\le 4\pi x/\sin^2\beta.
\]

Indeed the gain of \(F\) is \(\sin^k(\omega/2)\ge s^ke^{\kappa_- k\delta}\). Using \(e^t-1\le te^t\) for \(t\ge0\) gives \(\delta\le(\kappa_- k)^{-1}\log(1+4\pi\kappa_- kx/\sin^2\beta)\). Combine this with \(\delta\le W\) and the half-diameter formula. In particular \(R_{k+4,k}\le 2\pi x/\sin^2\beta\) without a noise restriction.

\textbf{Lower bound.} Now take the larger frequency to be \(\beta+\delta\) and the smaller one to be \(\beta\), where the difference filter has least gain. For \(0<\delta\le W\) and \(\xi\in\{\beta,\beta+\delta\}\) prescribe four differenced values

\[
z_j(\xi)=\frac{D\sin((j-3/2)\xi)}{2\sin\xi\cos(\xi/2)},\quad 0\le j\le3,
\]

where

\[
D=A\max_{\xi\in\{\beta,\beta+\delta\}}
2\sin\xi\cos(\xi/2)(2\sin(\xi/2))^k .
\]

Each vector is \(\Delta^k g(\xi)\) for a wave of amplitude at least \(A\), since differencing multiplies the complex coefficient by \((e^{i\xi}-1)^k\). The adjacent sums are \(-D,0,D\). Hence \(z(\beta)-z(\beta+\delta)=\gamma(1,-1,1,-1)\). As \(z_1(\xi)=-D/(4\cos^2(\xi/2))\), the mean value theorem gives \(|\gamma|\le D\delta/(4s^3)\). Also \(D\le2A(2s)^ke^{\kappa_+ k\delta}\).

On all \(k+4\) sites put \(r_j=\gamma(-1)^j/(-2)^k\). The sequence \(g(\beta)-g(\beta+\delta)-r\) has zero \(k\)th difference, so it can serve as the second trend, with the first trend zero. The noiseless distance is

\[
\|r\|_\infty\le As^k\delta e^{\kappa_+ k\delta}/(2s^3). \tag{6}
\]

For \(x>0\) choose \(d_0=\min\{W,1/(2\kappa_+),4s^3\}\) and \(\delta=d_0\min\{1,\log(1+kx)/k\}\). Then \(e^{\kappa_+ k\delta}\le\sqrt{1+kx}\) and \(\delta e^{\kappa_+ k\delta}\le d_0x\). Here \(\log(1+u)\le u/\sqrt{1+u}\) follows from \(2t\le2\sinh t\) with \(t=\tfrac12\log(1+u)\). Thus (6) is at most \(2\varepsilon\) and the risk is at least \(\delta/2\). The case \(x=0\) follows from Section 2. This proves Theorem 1.

For a sharper fixed-noise conclusion, take \(\delta=W\) in the construction before bounding \(D\) by the exponential in (6). Then \(D\le2A(2\cos(\beta/2))^k\), so \(\|r\|_\infty\le AW\cos^k(\beta/2)/(2s^3)\). For every fixed \(\rho>0\) both endpoints are therefore compatible with a common observation for all sufficiently large \(k\). The constant estimator \(\pi/2\) gives the matching upper bound \(W/2\).
\section{Explicit bounds by unit-gain filters}
\textbf{Lemma 6.} Given a pass angle \(\omega\) and a stop angle \(\theta\) at circular distance \(t\in(0,\pi]\), there is a polynomial \(G\) of degree at most \(\ell=\lceil\pi/t\rceil\) with \(\|G\|_1=1\), \(G(e^{i\omega})=1\) and \(G(e^{i\theta})=0\).

\emph{Proof.} Since \(\pi\le\ell t<\pi+t\le2\pi\), the cyclic gaps of \(e^{ij(\theta-\omega)}\), \(0\le j\le\ell\), are at most \(\pi\). The points lie in no open semicircle. Strict separation therefore places zero in their convex hull. For convex weights \(\lambda_j\) giving zero, take \(G(z)=\sum_{j=0}^{\ell}\lambda_j e^{-ij\omega}z^j\). \(\square\)

Use \(\theta=0\) and raise \(G\) to the \(k\)th power to obtain \(F\) of degree at most \(kL\). Products retain norm one by submultiplicativity and evaluation at the pass angle. With \(H=FJ\) we have \(M=n-kL-3\) and \(g=\sin^2\beta\). Under the first window and noise conditions of Theorem 3, \(M\ge n/2\) and \(b\le1\). Lemma 5 and the half-diameter formula give the first upper bound.

Alternatively multiply \(F\) by two filters from Lemma 6 with stop angles \(-\omega,-\nu\). Both circular distances are at least \(2\beta\), so each costs at most \(q\) degrees. Now \(g=1\), \(M=n-kL-2q-1\ge n/2\) under the second window condition, and \(8\rho\le1\) suffices. This proves the second upper bound. In either construction one may keep \(M\) explicitly to obtain \(R_{n,k}\le2\pi\rho/(gM)\) whenever \(M\ge1\) and \(8\rho\le g\).

For the lower bound put \(\delta=\min\{W,4\rho/n\}\). Take zero trends and the two waves \(A\cos((j-(n-1)/2)\xi)\) for \(\xi=\beta,\beta+\delta\). Centering is permitted by the free phase. Their distance is at most \(A(n-1)\delta/2\le2\varepsilon\), so the risk is at least \(\delta/2\). This proves Theorem 3.
\section{Locating the critical ratio}
The grid has a symmetric difference operator whose eigenvectors are ordered by polynomial degree. At the middle of a long grid its action on a wave of frequency \(\xi\) approaches multiplication by \(\sin^2(\xi/2)\). The first excluded polynomial degree has eigenvalue close to \((k/n)^2\). We make this comparison uniform in two directions.
\subsection{The grid operator}
On \(N\) sites \(0,\ldots,N-1\) define \(a_j=(j+1)(N-1-j)/N^2\) and

\[
(T_N f)_j=a_j(f_j-f_{j+1})+a_{j-1}(f_j-f_{j-1}). \tag{7}
\]

The outer coefficients \(a_{-1},a_{N-1}\) vanish. In {[}DLMF, (18.22.10)--(18.22.11){]} set both Hahn parameters to zero and replace the grid endpoint by \(N-1\). The coefficients there are \(-N^2a_j\) and \(-N^2a_{j-1}\), so division of the difference equation by \(N^2\) gives (7) with eigenvalue \(r(r+1)/N^2\). It is real symmetric. On \(j^r\) it returns a polynomial of degree at most \(r\) with coefficient \(r(r+1)/N^2\) at degree \(r\). Indeed the first-difference terms contribute \(2r/N^2\) from \(a_{j-1}-a_j\) and the second-order terms contribute \(r(r-1)/N^2\) from \(-(a_j+a_{j-1})\). Thus in the monomial basis it is triangular with distinct eigenvalues

\[
\lambda_r=r(r+1)/N^2,\qquad 0\le r<N.
\]

In increasing eigenvalue order the first \(k\) eigenvectors span exactly the sampled polynomials of degree less than \(k\) for \(k\le N\). All eigenvalues belong to \([0,1]\).
\subsection{A filter above the critical ratio}
\textbf{Lemma 7.} Fix \(0<\mu_0<s\). For all sufficiently large \(N\) with \(k/N\le \mu_0\), there is a real filter \(F\) of degree at most \(N-1\), divisible by \((z-1)^k\), with \(\|F\|_1\le1\) and \(|F(e^{i\xi})|\ge g_0>0\) on \(I\). The constants depend only on \(\mu_0,\beta\).

\emph{Proof.} Using only \(\mu_0,\beta\), fix a smooth real \(\chi\) on \([0,1]\) equal to zero on \([0,\mu_0^2]\) and one on \([s^2,1]\). Take the middle row \(j_\ast=\lfloor(N-1)/2\rfloor\) of \(\chi(T_N)\), defined by the spectral theorem. It kills all polynomial vectors of degree less than \(k\) since \(\lambda_{k-1}\le \mu_0^2\). Thus the polynomial with this row as coefficients vanishes at one to order at least \(k\), as seen by testing against falling factorials.

To bound the row norm, expand \(\chi(x)=\sum_{r\ge0} c_r P_r(2x-1)\), where \(P_r(\cos t)=\cos(rt)\). The cosine coefficients of the smooth periodic function \(\chi((1+\cos t)/2)\) are \(O((1+r)^{-4})\) by integration by parts. The matrix \(P_r(2T_N-\mathrm{Id})\) has spectral norm at most one and bandwidth at most \(r\). Each row therefore has \(\ell^1\) norm at most \(\sqrt{2r+1}\). In particular the row series has uniformly summable tails and norm at most \(B_\chi=\sum_r|c_r|\sqrt{2r+1}\).

Write \(U_j(\xi)=e^{ij\xi}\). For every fixed polynomial \(P\),

\[
e^{-ij_\ast\xi}(P(T_N)U(\xi))_{j_\ast}
\longrightarrow P(\sin^2(\xi/2))
\]

uniformly in \(\xi\). Indeed only a fixed number of neighboring coefficients occur, each converging to \(1/4\). Replacing them by \(1/4\) gives the translation-invariant operator with wave multiplier \((2-2\cos\xi)/4\). The uniform tail bound now gives the same limit for \(\chi\), hence limit one on \(I\). Dividing the row by \(B_\chi\) proves the claim with \(g_0=1/(2B_\chi)\). \(\square\)

For the upper half of Theorem 2 choose \((1+\eta)^{-1}<\mu<1\) and \(N=\lceil\mu n\rceil\). Then \(k/N\le \mu_0=s/((1+\eta)\mu)<s\). Apply Lemma 7 and use \(H=FJ\) with \(g=g_0\sin^2\beta\) and \(M=n-N-2\ge(1-\mu)n/2\) for large \(n\). Taking \(\rho_0=\min\{W/4,g/8\}\) gives the result by Lemma 5 and Theorem 3.
\subsection{Exponential approximation below the critical ratio}
\textbf{Lemma 8.} Fix \(0<\sigma_-<\sigma_+<1\). If \(\xi\in\mathbb R\), \(|\sin(\xi/2)|\le \sigma_-\) and \(k/N\ge \sigma_+\), then

\[
\inf_{\deg p<k}\max_{0\le j<N}|e^{ij\xi}-p(j)|\le C e^{-cN} \tag{8}
\]

with complex polynomials and constants depending only on \(\sigma_-,\sigma_+\).

\emph{Proof.} If \(k\ge N\), interpolate. Otherwise let \(\Pi\) be the orthogonal projection onto the first \(k\) eigenvectors of \(T_N\). Since \(\lambda_k\ge \sigma_+^2\), for every integer \(r\ge1\),

\[
\|(\mathrm{Id}-\Pi)U(\xi)\|_\infty
\le \sigma_+^{-2r}\|T_N^r U(\xi)\|_2 ,
\]

where \(U(\xi)\) denotes the wave vector of Section 6.2. Here \(\Pi\) commutes with \(T_N\), and the sup norm is bounded by the Euclidean norm. We bound the powers by factoring out that wave at each step.

Put \(q_0(z)=z(1-z)\), \(d=1/N\), and define on entire functions

\[
(\mathcal L f)(z)=q_0(z+d)[f(z)-e^{i\xi}f(z+d)]
+q_0(z)[f(z)-e^{-i\xi}f(z-d)].
\]

Equation (7) gives \((T_N^r U(\xi))_j=e^{ij\xi}(\mathcal L^r1)(j/N)\) exactly, including the endpoints. Let \(\|f\|_t\) be the maximum on the closed complex \(t\)-neighborhood of \([0,1]\). Fix \(\sigma_-^2<\sigma<\sigma_+^2\). We claim that for some \(t_0>0\), \(\Lambda>1\) and all sufficiently large \(N\),

\[
\|\mathcal L f\|_{t-\Lambda d}\le\sigma\|f\|_t,\qquad \Lambda d\le t\le t_0. \tag{9}
\]

Indeed the coefficient of \(f(z)\) after replacing both shifts by \(f(z)\) is \(4q_0(z)\sin^2(\xi/2)+(q_0(z+d)-q_0(z))(1-e^{i\xi})\). On \([0,1]\), \(4|q_0|\le1\). By continuity choose \(t_0\) small and then \(N\) large so the coefficient has modulus at most \((\sigma_-^2+\sigma)/2\) throughout the smaller neighborhood. For the two shift remainders, Cauchy\textquotesingle s derivative estimate along the segments from \(z\) to \(z\pm d\) gives \(|f(z\pm d)-f(z)|\le\|f\|_t/(\Lambda-1)\). Both weights are bounded by \(\|q_0\|_{t_0}\) there. Choosing \(\Lambda\) so that \(2\|q_0\|_{t_0}/(\Lambda-1)\le(\sigma-\sigma_-^2)/2\) proves (9).

Iterate with \(r=\lfloor t_0N/\Lambda\rfloor\). The projection error is at most \(\sqrt N(\sigma/\sigma_+^2)^r\), exponentially small in \(N\). The projected vector is a sampled polynomial. Enlarging \(C\) covers the finitely many smaller \(N\). \(\square\)

To finish Theorem 2, choose \(s<\sigma_-<\sigma_+<\min\{1,s/(1-\eta)\}\) and a fixed \(0<\delta\le W\) with \(\sin((\beta+\delta)/2)\le \sigma_-\). Apply (8) with \(N=n\) at both \(\beta\) and \(\beta+\delta\). The real parts are sampled real polynomials of degree less than \(k\). Taking real parts and using the negatives of the approximants times \(A\) as trends puts both noiseless vectors within \(ACe^{-cn}\) of zero. Thus the zero observation is compatible with both at the stated noise level. The risk is at least \(\delta/2\). This proves Theorem 2 with \(c_1=\delta/2\), \(C_2=C\) and \(c_2=c\).
\section{A conditional bit budget}
Suppose the noiseless samples to be encoded lie in \([-Y,Y]\) with known \(Y>0\). Uniform midpoint quantization with \(b_{\mathrm{bit}}\) bits per sample has maximum error \(Y2^{-b_{\mathrm{bit}}}\). For \(n\ge n_\ast=2kL+4q+2\) and target absolute frequency error \(\tau_{\mathrm{freq}}>0\), Theorem 3 gives the sufficient choice

\[
b_{\mathrm{bit}}(n)=\left\lceil\log_2\max\left\{2,\frac{8Y}{A},
\frac{4\pi Y}{An\tau_{\mathrm{freq}}}\right\}\right\rceil . \tag{10}
\]

For a common range valid across candidate windows, one can minimize this sufficient total \(n b_{\mathrm{bit}}(n)\) over the finite interval \(n_\ast\le n\le n_\ast b_{\mathrm{bit}}(n_\ast)\), since each sample uses at least one bit. For periods \(2\pi/\omega\), the absolute error is at most \(2\pi\tau_{\mathrm{freq}}/\beta^2\) because both frequencies lie in \(I\).

The range bound is an additional assumption for this encoder. Adversarial noise lower bounds need not apply to deterministic quantization, which realizes only particular errors.
\section{Open questions}
\begin{itemize}
\tightlist
\item
  Determine the convergence rate for vanishing noise when \(n/k\to1/s\), including the width of the transition and the behavior at \(n=\lceil k/s\rceil\). For fixed \(\xi\) the two roots in Appendix A coalesce at \(t_N=\sin(\xi/2)\). The integral (2) is of order \((v-\sin(\xi/2))^{3/2}\) just above this point, by comparison with the integral of a square root. This suggests a scale \(k-n\sin(\xi/2)=O(n^{1/3})\) for the projection transition. Whether the minimax risk has the same transition width remains open.
\item
  Find an efficient estimator with the same guarantees as the feasible-set midpoint for unrestricted trends.
\item
  Establish lower bounds for quantized observations with an explicit range constraint and variable precision.
\item
  Extend the results to several separated frequencies or errors introduced before taking logarithms.
\end{itemize}
\appendix
\section{Proof of Theorem 4}
We first compute the Fourier coefficients of the grid eigenvectors, then use them to estimate the distance of a wave from the trend space. Duality converts that distance into a filter gain.
\subsection{A finite Fourier transform}
Let \(u_r\) be a real Euclidean unit eigenvector of (7) of degree \(r\). We take the complex inner product linear in its first argument. Write \(\theta=\xi/2\) for \(0<\xi<\pi\) and \(m_r=N-1-r\). With \(Q(z)=1-2z\cos\theta+z^2\), define \(C_m^{(r+1)}(\cos\theta)=[z^m]Q(z)^{-r-1}\). Then

\[
|\langle U(\xi),u_r\rangle|
=r!\sqrt{\frac{(2r+1)(N-r-1)!}{(N+r)!}}\,
(2\sin\theta)^r |C_{m_r}^{(r+1)}(\cos\theta)|. \tag{A.1}
\]

We give a derivation to specify the normalization. Set \(h_j=\binom{j+r}{r}\binom{N-1-j}{r}\) for \(0\le j\le m_r\), zero elsewhere. Let \(d_j\) be the coefficients of \((1-z)^r\sum_j h_jz^j\). For every polynomial \(p\),

\[
\sum_{j=0}^{N-1}d_jp(j)=(-1)^r\sum_{j=0}^{m_r}h_j\Delta^rp(j).
\]

On the grid \(d_j\) is the \(r\)th backward difference of the polynomial defining \(h_j\), since that polynomial vanishes at the \(r\) extra sites on either side of its support. Thus \(d_j\) has degree \(r\) and leading coefficient \((-1)^r(2r)!/(r!)^3\). It is orthogonal to every lower degree, so its normalization is \(u_r\) up to sign. Testing against \(d_j\) itself gives

\[
\sum_jd_j^2=\binom{2r}{r}\sum_jh_j
=\binom{2r}{r}\binom{N+r}{2r+1}. \tag{A.2}
\]

The last sum follows by multiplying two binomial series. Likewise, factoring \(Q(z)=(1-e^{i\theta}z)(1-e^{-i\theta}z)\) gives \(\sum_j h_j e^{ij\xi}=e^{im_r\theta}C_{m_r}^{(r+1)}(\cos\theta)\). Evaluating the polynomial with coefficients \(d_j\) proves (A.1).
\subsection{A single dominant saddle}
For the broader theory of uniform ultraspherical asymptotics see Dunster {[}Du, §4{]}. The Gegenbauer degree here is \(N-1-r\) and its parameter is \(r+1\), corresponding to equal Jacobi parameters \(r+1/2\). We derive the logarithmic estimate directly away from the turning point.

Consider sequences with \(r/N\to t\in(0,1)\) and \(\xi\to\xi_0\in(0,\pi)\) such that \(\sin(\xi_0/2)<t\). We show that

\[
N^{-1}\log|\langle U(\xi),u_r\rangle|\longrightarrow-\Phi(\xi_0,t). \tag{A.3}
\]

Use \(t_N=(r+1)/N\) so \(m_r=N(1-t_N)\) exactly. For all sufficiently large \(N\) we have \(\sin\theta<t_N<1\). The smaller positive solution of \((1+t_N)R^2-2R\cos\theta+1-t_N=0\) is

\[
R=\frac{\cos\theta-\sqrt{t_N^2-\sin^2\theta}}{1+t_N}\in(0,1).
\]

On \(|z|=R\) the minimum of \(|Q(z)|\) occurs only at \(R\). Indeed \(|Q(Re^{i\varphi})|^2\) is quadratic in \(\cos\varphi\) with leading coefficient \(4R^2\) and vertex \(\cos\theta(1+R^2)/(2R)>1\), since \(\cos\theta(1+R^2)-2R=(1-R^2)\sqrt{t_N^2-\sin^2\theta}\). Hence the minimum is nondegenerate in \(\varphi\).

Cauchy\textquotesingle s formula writes the coefficient as \(Q(R)^{-N t_N}R^{-m_r}\) times the average over \([-\pi,\pi]\) of \(\exp(N f(\varphi))\), where

\[
f(\varphi)=-t_N\log\frac{Q(Re^{i\varphi})}{Q(R)}-i(1-t_N)\varphi .
\]

Use the analytic logarithm of \(Q\) in the open unit disk normalized at zero. The quadratic equation gives \(f'(0)=0\). Conjugate symmetry and the strict quadratic minimum give \(f''(0)=-B<0\). The parameters converge to an interior point of the region \(0<\sin\theta<t_N<1\). Thus \(B\) has a positive limit, third derivatives near zero are uniformly bounded, and \(\Re f\) is uniformly negative outside any fixed small neighborhood of zero. Within that neighborhood \(\Re f\le-c\varphi^2\) for a common \(c>0\). The contribution from the complement is exponentially small, hence \(o(N^{-1/2})\). Rescaling by \(\sqrt N\) and applying dominated convergence gives the average \((1+o(1))/\sqrt{2\pi NB}\). In particular no exponential cancellation occurs.

By Stirling\textquotesingle s formula the normalized logarithm in (A.3) is \(\Psi(t_N,\theta)+o(1)\), where

\[
\begin{aligned}
\Psi(t_N,\theta)={}&t_N\log(2t_N\sin\theta)
+\tfrac12(1-t_N)\log(1-t_N)-\tfrac12(1+t_N)\log(1+t_N)\\
&-t_N\log Q(R)-(1-t_N)\log R .
\end{aligned}
\]

The derivative in \(R\) of the last two terms vanishes at the chosen root. Thus \(\partial_\theta \Psi=t_N\cot\theta-2t_N R\sin\theta/Q(R)=\sqrt{t_N^2-\sin^2\theta}/\sin\theta\), using \(Q(R)=t_N(1-R^2)\). At \(\sin\theta=t_N\), substitution of \(R=\sqrt{(1-t_N)/(1+t_N)}\) gives \(\Psi=0\). Integrating at fixed \(t_N\) gives \(\Psi(t_N,\theta)=-\Phi(2\theta,t_N)\). Now \(t_N\to t\) and \(\theta\to\xi_0/2\), so continuity proves (A.3).

If \(r/N\to1\), we only need the corresponding upper limit. The binomial expansion gives \(|C_{m_r}^{(r+1)}(\cos\theta)|\le\binom{N+r}{m_r}=\exp(o(N))\). Applying Stirling\textquotesingle s formula in (A.1) yields a limsup at most \(\log\sin(\xi_0/2)=-\Phi(\xi_0,1)\), with \(\log 0=-\infty\) for a vanishing coefficient.
\subsection{Uniform polynomial approximation}
Write \(E_{N,k}(\xi)\) for the left side of (8). Let \(k=k_N<N\) be positive integers with \(k_N/N\to v\in[0,1]\). Then, uniformly on \(I\),

\[
N^{-1}\log E_{N,k}(\xi)=-\Phi(\xi,v)+o(1). \tag{A.4}
\]

Indeed, for \(k<N\) put \(\Gamma_N=\max_{k\le r<N}|\langle U(\xi),u_r\rangle|\). Orthogonal projection and norm comparison give \(\Gamma_N/\sqrt N\le E_{N,k}(\xi)\le\sqrt N \Gamma_N\). Take any sequence \(\xi\to\xi_0\in I\). If \(\sin(\xi_0/2)<v<1\), choosing \(r=k\) gives the lower limit by (A.3). When \(v=1\), apply the filter \(((z-1)/2)^k\) to the error of any approximant. Since \(k<N\), at least one entry remains, giving \(E_{N,k}(\xi)\ge\sin^k(\xi/2)\). The filter has coefficient norm one. Taking normalized logarithms gives a liminf at least \(\log\sin(\xi_0/2)=-\Phi(\xi_0,1)\).

For the upper limit when \(\sin(\xi_0/2)<v\le1\), take a subsequence realizing the limsup and then a further subsequence on which a maximizing index satisfies \(r/N\to t\in[v,1]\). Equation (A.3), its endpoint bound and monotonicity in \(t\) suffice. If \(\sin(\xi_0/2)\ge v\), the zero polynomial gives the upper bound one. For the lower limit take \(r=\lfloor tN\rfloor\) with \(\sin(\xi_0/2)<t<1\) and then let \(t\) decrease to \(\sin(\xi_0/2)\) in (A.3). This argument includes \(v=0\) since every such \(t\) is positive and \(\lfloor tN\rfloor\ge k_N\) eventually. Compactness of \(I\) and continuity of \(\Phi\) now give uniformity.
\subsection{From approximation to estimation}
\emph{Proof of Theorem 4.} For \(N=n-3\), finite-dimensional complex norm duality gives

\[
E_{N,k}(\omega)=\max\{|F(e^{i\omega})|:\deg F<N,\ \|F\|_1\le1,\ (z-1)^k\mid F\}.
\]

Indeed a norming functional on the quotient by the sampled polynomial space lifts to a linear functional of norm one annihilating that space. Its coefficients satisfy the required moment conditions by testing against falling factorials. Conversely every such filter bounds the distance from below.

Multiply a maximizing filter by \(J\) from Section 3. Since \(\deg F\le n-4\), we may take \(D_H=n-2\) and \(M=1\). For a compatible pair \(\omega\ge\nu\), use the larger frequency as the pass angle. Lemma 5 with \(g=\sin^2\beta\,E_{n-3,k}(\omega)\) yields

\[
\omega-\nu\le
\frac{4\pi\rho}{\sin^2\beta\,E_{n-3,k}(\omega)}
=\frac{4\pi\rho}{\sin^2\beta}
\exp\{n[\Phi(\omega,v)+o(1)]\}. \tag{A.5}
\]

The error term is uniform in the pair by (A.4) with \(N=n-3\) and polynomial cutoff \(k_{N+3}\), since \(k_{N+3}<N\) eventually, \(k_{N+3}/N\to v\) and \((n-3)/n\to1\). This also applies where \(\Phi(\omega,v)=0\).

For the reverse construction, if \(E_{n,k}(\xi)\le\rho\), the zero observation is feasible at \(\xi\). Indeed a best complex approximant exists in the finite-dimensional sampled polynomial space. Its real part times \(-A\) cancels the wave \(A\cos(j\xi)\) to within \(A\rho\). Thus any two such frequencies give a lower bound of half their gap.

\textbf{A bound for vanishing noise.} If \(\omega_\ast(0)<\pi-\beta\), fix \(\omega_\ast(0)<\zeta<\pi-\beta\). Then \(v<\sin(\zeta/2)\). Choose \(v<\mu_0<\sin(\zeta/2)\), so \(k/(n-3)\le\mu_0\) eventually. In the proof of Lemma 7 take the cutoff zero on \([0,\mu_0^2]\) and one on \([\sin^2(\zeta/2),1]\). The row norm bound and uniform middle-row limit give a filter with gain at least \(g_\zeta>0\) throughout \([\zeta,\pi-\beta]\). Duality therefore gives \(E_{n-3,k}(\omega)\ge g_\zeta\) for \(\omega\ge\zeta\). For smaller \(\omega\) the gap is at most \(\zeta-\beta\). By the first inequality of (A.5),

\[
2R_{n,k}(\rho_n)\le
\max\left\{\zeta-\beta,\frac{4\pi\rho_n}{g_\zeta\sin^2\beta}\right\}.
\]

First let \(n\to\infty\) with \(\rho_n\to0\), then let \(\zeta\downarrow\omega_\ast(0)\). This gives \(2\limsup R_{n,k}(\rho_n)\le\omega_\ast(0)-\beta\), also true by the band diameter if \(\omega_\ast(0)=\pi-\beta\). For \(v\le s\) we have \(\omega_\ast(\tau)=\beta\) for every \(\tau\ge0\), so this proves all claims in that range, including \(v=s\). Henceforth assume \(v>s\).

\textbf{Exponential bounds.} The upper bound in (4) follows from (A.5), \(\Phi(\omega,v)\le\Phi_\beta\) and the half-diameter formula. Choose \(0<\delta\le W\) so small that \(\Phi(\beta+\delta,v)>\Phi_\beta-\eta/2\). By (A.4) with \(N=n\), both \(\beta\) and \(\beta+\delta\) admit the zero observation whenever \(\rho\ge e^{-n(\Phi_\beta-\eta)}\) for large \(n\). This gives \(c_\eta=\delta/2\).

\textbf{Limit for \(\tau>0\).} Take a subsequence attaining the limsup of the risk, and on it choose compatible pairs \(\omega_n\ge\nu_n\) with gaps within \(1/n\) of twice the risk. By compactness pass to a further subsequence with both endpoints convergent. If the limiting gap is positive, (A.5) and \(\rho_n=\exp(-n[\tau+o(1)])\) imply \(\Phi(\lim\omega_n,v)\ge\tau\). Thus \(\lim\omega_n\le\omega_\ast(\tau)\). Since \(\nu_n\ge\beta\), the limiting gap is at most \(\omega_\ast(\tau)-\beta\). The same bound holds trivially for a zero gap.

If \(\omega_\ast(\tau)>\beta\), every fixed \(\xi\) strictly between \(\beta\) and \(\omega_\ast(\tau)\) satisfies \(\Phi(\beta,v)\ge\Phi(\xi,v)>\tau\). By (A.4), both frequencies admit the zero observation eventually. The liminf of the risk is at least \((\xi-\beta)/2\). Letting \(\xi\) increase to \(\omega_\ast(\tau)\) proves (3). If \(\omega_\ast(\tau)=\beta\), nonnegativity suffices.

\textbf{Limit for \(\tau=0\).} The vanishing-noise bound above supplies the upper limit. For any fixed \(\beta<\xi<\omega_\ast(0)\) we have \(\Phi(\beta,v)\ge\Phi(\xi,v)>0\). Since \(\log\rho_n=o(n)\), (A.4) gives \(E_{n,k}(\beta),E_{n,k}(\xi)\le\rho_n\) eventually. The common zero observation gives the lower bound \((\xi-\beta)/2\). Let \(\xi\uparrow\omega_\ast(0)\).

In particular, if also \(v=1\), then \(\Phi(\pi-\beta,1)=-\log\cos(\beta/2)>0\). The same argument applies directly at \(\xi=\pi-\beta\), so the two endpoints are compatible for every sufficiently large \(n\). The exact risk is then \(W/2\). \(\square\)

\section*{AI assistance}
ChatGPT developed the arguments and drafted the manuscript. Claude Opus 5.6 and Gemini 3.1 Pro reviewed versions 0.1 through 0.4. The first Claude report proposed the all-noise formula, unit-gain treatment of negative frequencies and critical-ratio conjecture. ChatGPT (GPT-6) developed the grid-operator proof in Section 6. The second Claude report suggested the projection formula, rate function and transition-scale question. ChatGPT developed the saddle-point proof. The third Claude report proposed the limiting risk formula for interior ratios and suggested its subexponential extension. ChatGPT developed the endpoint argument. The fourth Claude report suggested the extension to ratios at or below the critical degree fraction and identified the connection to McBee. ChatGPT checked the proofs and prepared this revision.
\end{document}